\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Ordinary cusps after one billiard reflection},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[prop]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\U}{\Omega}
\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\mathsf T}
\newcommand{\ang}{\mathbb T}
\newcommand{\eps}{\varepsilon}

\title{Ordinary cusps after one billiard reflection}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the envelope of the full lines obtained by reflecting rays from an interior point of a smooth strictly convex plane mirror. If the mirror is not an ellipse, a nonempty open set of sources gives at least five distinct finite ordinary cusps after one reflection. Each counted cusp comes from just one point of reflection. For positive curvature the sharp lower bound is six. When curvature vanishes, the bound depends on the number of its zeros and how many have order two. We allow zeros of infinite order. Infinitely many zeros force infinitely many ordinary cusps for almost every source. We obtain these bounds by moving the source to cancel a Fourier coefficient or to create extra extrema on arcs of positive curvature. With exactly two zeros of curvature we use an inscribed ellipse with contact of multiplicity at least six. For each integer~$n\ge3$ we also construct analytic mirrors near the circle with maximum cusp count~$2n$. We determine the asymptotics of two radii, one for the largest central disk where the maximum holds almost everywhere and one for the supremum of source distances giving more than four cusps.
\end{abstract}

\section{The first caustic and its cusps}\label{sec:main}

Can cusp counts after one reflection distinguish ellipses from other smooth convex mirrors? Bor and Tabachnikov~\cite[\S1, Theorem~1 and Conjecture~3]{BT} proved a four-cusp lower bound for generic interior sources at each reflection number. They asked whether every nonellipse admits a source and a reflection number giving more than four cusps. Bor, Spivakovsky and Tabachnikov~\cite[p.~3, Conjecture~2]{BST} asked for a fixed reflection number working on a nonempty open set of sources. We prove that one reflection suffices.

Different points of reflection can produce the same point of the caustic, even for an ellipse. Differentiation with respect to the source lets us separate their images. Another difficulty is that zero curvature can force a singularity to remain degenerate for every source. We seek extrema on positive-curvature arcs by moving the source. When curvature is positive everywhere, we cancel a Fourier coefficient. When it vanishes, we create a minimum near the boundary. With exactly two zeros, a focus of an inscribed ellipse helps us produce a second minimum away from the source.

\paragraph{The reflected lines.}
Let~$K\subset\R^2$ be a compact convex body with nonempty interior~$\U$ and smooth ($C^\infty$) regular boundary~$C=\partial K$ containing no line segment. Let~$\ell$ be its perimeter and~$S=\R/\ell\mathbb Z$. The arclength parametrization~$P\colon S\to C$ traverses~$C$ once counterclockwise. A subscript~$s$ means differentiation in arclength~$s\in S$ with the source fixed. Let~$J\colon\R^2\to\R^2$ be the rotation~$J(x,y)=(-y,x)$ and put~$T=P_s$. The curvature~$k\colon S\to[0,\infty)$ is given by~$T_s=kJT$. For~$(s,O)\in S\times\U$ put
\begin{equation*}
 r=|P(s)-O|,\qquad u=(P(s)-O)/r,\qquad v=2(u\cdot T)T-u\,.
\end{equation*}
Here~$|\cdot|$ and~$\cdot$ denote the Euclidean norm and inner product. We use the full reflected lines~$P+\R v$, as in the pencil description of~\cite[\S2.2, Definitions 1--3]{BST}. Signed travel along a line may be negative.

A point~$[X:z]\in\RP^2$ is a nonzero pair~$(X,z)\in\R^2\times\R$ up to nonzero real scaling. For~$z\ne0$ it is finite, with affine coordinate~$X/z$. The points with~$z=0$ lie at infinity. The reflected line has equation~$L\cdot(X,z)=0$ with~$L=(Jv,-Jv\cdot P)$, so~$[L]$ is a point of the dual projective plane. Using the cross product in~$\R^3$, define the envelope map and the first caustic by
\begin{equation}\label{eq:env}
 Q_O\colon S\longrightarrow\RP^2,\qquad Q_O(s)=[L\times L_s],\qquad \Gamma_1(O)=Q_O(S)\,.
\end{equation}
Both~$L$ and~$L_s$ annihilate a representative of~$Q_O(s)$. Section~\ref{sec:test} shows that~\eqref{eq:env} is defined everywhere.

\paragraph{What we count.}
A parameter~$s$ is singular if~$\partial_s Q_O(s)=0$. Put
\begin{equation*}
 E_O=\{s\in S:\partial_s Q_O(s)=0,\ Q_O^{-1}(\{Q_O(s)\})=\{s\}\}\,.
\end{equation*}
We call the points of~$Q_O(E_O)$ \emph{tips}. A point is an \emph{ordinary cusp} if a local smooth diffeomorphism carries the entire image germ there to the germ of~$\{(x,y):y^2=x^3\}$ at the origin. Write~$\#$ for cardinality, counting every infinite set as~$\infty$. Define~$N_C\colon\U\to\{0,1,2,\ldots\}\cup\{\infty\}$ by
\begin{equation*}
 N_C(O)=\#\{s\in E_O: Q_O(s)\text{ is a finite ordinary cusp of }\Gamma_1(O)\}\,.
\end{equation*}
Uniqueness of the preimage ensures that this counts distinct points. Set
\begin{equation*}
 Z=\{s\in S:k(s)=0\},\qquad m=\# Z,\qquad d=\#\{s\in Z:k_{ss}(s)>0\}\,.
\end{equation*}
We call the elements of~$Z$ \emph{flats} and those counted by~$d$ \emph{quadratic flats}. A circle counts as an ellipse. We use planar Lebesgue measure for sources and write~$\operatorname{dist}(O,C)=\min_{s\in S}|O-P(s)|$.

\begin{main}\label{th:count}
Suppose~$C$ is not an ellipse. If~$m$ is finite, there is a nonempty open set~$U\subset\U$ such that for every~$O\in U$ at least~$B(m)$ finite ordinary cusp tips come from positive curvature, where
\begin{equation}\label{eq:bound}
 B(0)=6,\qquad B(1)=5,\qquad B(2)=6,\qquad B(m)=m+2\quad(m\ge3)\,.
\end{equation}
Every flat contributes a further finite tip, ordinary exactly at the quadratic flats. In particular,
\begin{equation*}
 N_C(O)\ge B(m)+d,\qquad
 \#\{\text{finite tips of }\Gamma_1(O)\}\ge B(m)+m\,.
\end{equation*}
If~$0<m<\infty$, one may require~$\operatorname{dist}(O,C)<\eta$ throughout~$U$ for any prescribed~$\eta>0$. If~$Z$ is infinite, $N_C(O)$ is infinite for almost every~$O\in\U$, and every finite lower bound on~$N_C$ holds on some nonempty open set.
\end{main}

Thus every nonellipse admits an open set with at least five ordinary tips. Six are guaranteed except possibly with one or three flats, all nonquadratic. Even in these two cases there are at least six finite tips. We do not settle whether six \emph{ordinary} tips are always attainable in the exceptional cases.

\begin{main}\label{th:generic}
For any~$C$ as above, for almost every~$O\in\U$ every singular parameter gives a finite tip. All such tips at positive curvature are ordinary. The sources for which every flat gives a finite tip form an open set of full measure in~$\U$.
\end{main}

Sections~\ref{sec:test} and~\ref{sec:sep} prove Theorem~\ref{th:generic}. Sections~\ref{sec:polar}--\ref{sec:two} use it to prove Theorem~\ref{th:count}. The polar calculation also gives~$N_C(O)\le4$ for every interior source in an ellipse, with equality almost everywhere (Proposition~\ref{prop:ellipse}). Consequently the inequality~$N_C(O)\le4$ for every interior source characterizes ellipses.

To test optimality, fix an origin and put~$\ang=\R/(2\pi\mathbb Z)$, $e\colon\ang\to\R^2$, $e(\theta)=(\cos\theta,\sin\theta)$. The support function~$p\colon\ang\to\R$ of~$K$ is~$p(\theta)=\max_{X\in K}X\cdot e(\theta)$.

\begin{main}\label{th:sharp}
Fix an integer~$n\ge3$ and put~$D_n=n(n^2-1)/3$. For all sufficiently small~$\eps>0$, the support function
\begin{equation*}
 p(\theta)=1+\eps\cos(n\theta),\qquad \theta\in\ang\,,
\end{equation*}
defines a body~$K_\eps$ with analytic, positively curved, nonelliptic boundary~$C_\eps$. Write~$\U_\eps=\operatorname{int}K_\eps$ and~$N_\eps=N_{C_\eps}$. Then
\begin{equation*}
 \max_{O\in\U_\eps} N_\eps(O)=2n\,,
\end{equation*}
and the maximum holds on a nonempty open set. Define two radii by
\begin{align*}
 R_{\rm in}(\eps)&=\sup\{r\in[0,1-\eps]: N_\eps(O)=2n\text{ for almost every }O\text{ with } |O|<r\}\,,\\
 R_{\rm out}(\eps)&=\sup\{|O|:O\in\U_\eps,\ N_\eps(O)>4\}\,.
\end{align*}
They satisfy
\begin{equation}\label{eq:limits}
 \lim_{\eps\downarrow0}\frac{R_{\rm in}(\eps)}{\sqrt\eps}=\sqrt{2D_n},\qquad
 \lim_{\eps\downarrow0}\frac{R_{\rm out}(\eps)}{\sqrt\eps}=\sqrt{nD_n}\,.
\end{equation}
\end{main}

For~$n=3$ the bound of six for positive curvature is therefore sharp. In this example the largest central disk with six ordinary tips almost everywhere has radius asymptotic to~$4\sqrt\eps$, and sources with more than four reach distances asymptotic to~$\sqrt{24\eps}$. By a harmonic of order~$j\ge1$ we mean a function~$a\cos(j\theta)+b\sin(j\theta)$ with~$j$ an integer and~$a,b\in\R$. Section~\ref{sec:sharp} proves Theorem~\ref{th:sharp} by comparing the second harmonic from the displaced source with the harmonic of order~$n$ from the mirror.

\section{A scalar equation for singular parameters}\label{sec:test}

The derivative of the envelope is easiest to study on the dual curve of reflected lines. Choose local real lifts~$\alpha,\beta$ of the angles of~$u=e(\alpha)$ and~$T=e(\beta)$ so that~$\delta=\beta-\alpha\in(0,\pi)$. In fact~$\sin\delta=u\cdot(-JT)>0$ by strict support. For fixed~$O$ define~$H_O\colon S\to[0,\infty)$ and two auxiliary functions by
\begin{equation}\label{eq:H}
 H=H_O=\frac{k}{\sin^3\delta},\qquad
 \sigma=\frac{\sin\delta}{r},\qquad b=2k-\sigma\,.
\end{equation}
In particular~$H_s=\partial_sH_O$. For a smooth function~$f$ and an integer~$j\ge1$, a zero at~$x$ has order~$j$ if~$f^{(i)}(x)=0$ for~$0\le i<j$ and~$f^{(j)}(x)\ne0$. A simple zero has order one. A zero has infinite order if all derivatives vanish. Since~$P-O=ru$, we have~$r_s=\cos\delta$, $\alpha_s=\sigma$ and~$\delta_s=k-\sigma$. The angle of~$v$ is~$2\beta-\alpha$, so~$v_s=bJv$.

\begin{lemma}\label{lem:test}
The projective line curve~$[L]$ is immersed. The envelope is
\begin{equation}\label{eq:q}
 Q_O(s)=[bP+\sin\delta\,v:b]\,.
\end{equation}
Its singular parameters are precisely the zeros of~$H_s$. At the sole preimage of a point, the image is an ordinary cusp if and only if~$H_s$ has a simple zero there.
\end{lemma}

\begin{proof}
Write~$M=Jv$. At the parameter of evaluation choose fixed spatial coordinates with origin~$P$ and oriented basis~$(M,-v)$. Since~$M_s=-bv$, $M\cdot T=-\sin\delta$ and~$v\cdot T=\cos\delta$, the rows of the line vector and its derivatives in this frame are
\begin{equation*}
 \begin{pmatrix}L\\ L_s\\ L_{ss}\end{pmatrix}
 =\begin{pmatrix}1&0&0\\0&b&\sin\delta\\-b^2&b_s&(2b-k)\cos\delta\end{pmatrix}.
\end{equation*}
The first two rows are independent and their common kernel gives~\eqref{eq:q}. As~$\sigma_s=(k-2\sigma)\cos\delta/r$, we obtain
\begin{equation}\label{eq:det}
 \det(L,L_s,L_{ss})=b(2b-k)\cos\delta-b_s\sin\delta
 =-2\sin^4\delta\,H_s\,.
\end{equation}

In a local projective chart and a regular parameter~$x$, the dual curve is a graph~$(x,f(x))$. Use primes for derivatives in~$x$. Taking the line representative~$(-x,-1,f(x))$ gives envelope coordinates
\begin{equation}\label{eq:chart}
 q(x)=(f'(x),f(x)-xf'(x)),\qquad q'(x)=f''(x)(1,-x)\,.
\end{equation}
A projective change of frame multiplies the determinant by a nonzero constant. Rescaling the representative or changing the parameter multiplies it by the cube of a nonzero smooth factor. Thus~$f''=\gamma H_x$ for a smooth nowhere zero~$\gamma$, including at zeros of~$H_x$.

When~$f''=0$ the determinant of~$q'',q'''$ is~$-2(f''')^2$. By the ordinary cusp criterion~\cite[Fact~2.1]{MSST}, a nonzero determinant gives an ordinary parametrized cusp germ, meaning that smooth local changes of parameter and target coordinates reduce the map to~$t\mapsto(t^2,t^3)$. With a unique preimage, compactness excludes other parts of the curve from a sufficiently small neighborhood of the tip.

For the converse, center~$x$ at the parameter in question and let a smooth target diffeomorphism~$\Psi$ carry the image germ to~$(z^2,z^3)$. At the tip~$q'(0)=0$, since the first transformed coordinate has a minimum and the second has absolute value equal to the first to the power~$3/2$. By uniqueness the map is nonconstant on every neighborhood, so there are~$x_j\to0$ with~$q'(x_j)\ne0$. Write
\begin{equation*}
 (A(x),B(x))=D\Psi(q(x))(1,-x)\,.
\end{equation*}
At~$x_j$ this vector is parallel to~$(1,3z_j/2)$, where~$\Psi(q(x_j))=(z_j^2,z_j^3)$. Thus~$B(0)=0$ and~$A(0)\ne0$. The derivative of the vector at zero is~$D\Psi(q(0))(0,-1)$, independent of its value. Hence~$z(x)=2B(x)/(3A(x))$ has~$z'(0)\ne0$. Taylor expansion of~$(\Psi q)_1(x_j)=z(x_j)^2$ gives~$(\Psi q)_1''(0)=2z'(0)^2\ne0$. This forces~$q''(0)\ne0$, as required.
\end{proof}

At every flat, $k_s=0$ and~$H_{ss}=k_{ss}/\sin^3\delta$. Thus a quadratic flat is a zero of order two of~$k$ and gives a simple zero of~$H_s$ for every source. More generally, if~$k$ vanishes to order~$2j$ with~$j\ge1$, then~$H_s$ vanishes to order~$2j-1$. Singularity alone gives no ordinary cusp count at a higher order flat.

\section{Separating tips from other branches}\label{sec:sep}

For mirrors with~$k>0$ everywhere, Bruce, Giblin and Gibson~\cite[\S3, pp.~52--54]{BGG} studied local genericity by excluding foci of conics whose local graphs agree with the mirror through order four. Here we must also exclude other preimages, even for an image outside the mirror. Treating both impact parameters as variables allows us to handle a nondiscrete set of flats.

\paragraph{Simple zeros and infinity.}
A subscript~$O$ in~$Q_O$ or~$H_O$ labels the source. We write~$D_O$ for differentiation with respect to the source, keeping the other variables fixed. Thus for a smooth function~$F$ on an open subset of~$S\times\U$,
\begin{equation*}
 D_O F(s,O)[w]=\left.\frac{\dd}{\dd t}F(s,O+tw)\right|_{t=0}\qquad(w\in\R^2)\,.
\end{equation*}
We use Sard's theorem~\cite[p.~883]{Sard} in countably many smooth charts. In particular, if a smooth real equation~$F(s,O)=0$ has~$D_O F\ne0$, its zero set is a surface, and projection to~$O$ has a critical point precisely when~$F_s=0$. This follows by testing the vertical direction in the tangent space. All projections below are smooth, from dimension two or three to dimension two.

For fixed~$s$, the polar data~$(r,\delta)$ are smooth local coordinates of~$O$. Since~$b_r=\sin\delta/r^2>0$, almost every source has only simple zeros of~$b$. At such a zero the last coordinate in~\eqref{eq:q} has nonzero derivative, so the envelope is regular there. All singular images are therefore finite for almost every source.

On~$\{k>0\}$ put~$D=k^{-1/3}$ and use the equivalent critical equation
\begin{equation*}
 G=(H^{-1/3})_s=D_s\sin\delta+D\cos\delta\,(k-\sigma)=0\,.
\end{equation*}
Here~$G_r=D\cos\delta\sin\delta/r^2$, and when~$\cos\delta=0$ we have~$G_\delta=-D(k-1/r)$. The two derivatives can vanish together only if~$O=P+JT/k$. The set of centers of curvature
\begin{equation*}
 \mathcal E=\{P(s)+JT(s)/k(s):s\in S,\ k(s)>0\}
\end{equation*}
has area zero since it is the image of a countable union of compact subarcs under a smooth map. Excluding it, Sard's theorem for~$G$ shows that all positive-curvature zeros of~$H_s$ are simple for almost every source.

\paragraph{The differential with respect to the source.}
At a finite image use affine coordinates and set
\begin{equation}\label{eq:lambda}
 Q=Q_O(s)=P+r\lambda v,\qquad
 \lambda=\frac{\sin\delta}{2kr-\sin\delta},\qquad W=Q-O=r(u+\lambda v)\,.
\end{equation}
Let~$A=D_O Q\colon\R^2\to\R^2$ in this affine chart and write~$A^{\tr}$ for its Euclidean transpose. Under~$\dd O=a u+cJu$ we have~$\dd r=-a$, $\dd\delta=c/r$ and~$\dd v=Jv\,\dd\delta$. Differentiating~$r\lambda$ gives~$\lambda^2a+\lambda(\lambda+1)\cot\delta\,c$. Hence
\begin{equation}\label{eq:A}
 [A]_{(u,Ju)\to(v,Jv)}
 =\begin{pmatrix}\lambda^2&\lambda(\lambda+1)\cot\delta\\0&\lambda\end{pmatrix}.
\end{equation}

\begin{lemma}\label{lem:cubic}
For fixed~$s,O$ with finite image and for every~$w\in\R^2$, put~$D_0=(\lambda+1)\cot\delta$. Then
\begin{equation}\label{eq:cubic}
 |w|^2 w\cdot AW+|A^{\tr}w|^2 w\cdot W
 =r\lambda^2(\lambda+1)\big((\lambda-1)^2+D_0^2\big)(w\cdot v)^3\,.
\end{equation}
If~$k>0$ and~$O\notin\mathcal E$, the coefficient of the cube is nonzero.
\end{lemma}

\begin{proof}
Let~$w=a v+cJv$, $C_2=\cos(2\delta)$ and~$S_2=\sin(2\delta)$. The angle from~$u$ to~$v$ is~$2\delta$. Set~$Y=\lambda+C_2$ and~$Z_0=1+\lambda C_2+D_0 S_2$. By~\eqref{eq:A}, $A^{\tr}w=\lambda^2a u+\lambda(D_0a+c)Ju$. The left side of~\eqref{eq:cubic} divided by~$r\lambda^2$ becomes
\begin{equation*}
 (a^2+c^2)(Z_0 a+S_2c)+\big(\lambda^2a^2+(D_0a+c)^2\big)(Ya-S_2c)\,.
\end{equation*}
The pure~$c^3$ terms cancel. Substituting~$C_2=(\cot^2\delta-1)/(1+\cot^2\delta)$ and~$S_2=2\cot\delta/(1+\cot^2\delta)$ gives
\begin{align*}
 (1+\lambda)(1+C_2)&=D_0 S_2,\qquad 2D_0Y=(\lambda^2-1+D_0^2)S_2\,,\\
 Z_0+(\lambda^2+D_0^2)Y&=(\lambda+1)\big((\lambda-1)^2+D_0^2\big)\,.
\end{align*}
The first line cancels the mixed terms and the second gives the remaining coefficient. Positive curvature excludes~$\lambda=-1$, and~$\lambda$ never vanishes. If~$\lambda=1$ and~$\cot\delta=0$, then~$r=1/k$ and~$O$ is a center of curvature.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:generic}]
It remains to exclude other preimages and prove openness at the flats. Use tildes for the data at another parameter~$\tilde s\ne s$. On the open set of triples~$(s,\tilde s,O)$ with distinct parameters and~$b(s,O)\ne0$, set
\begin{equation*}
 w=J\tilde v,\qquad I(s,\tilde s,O)=w\cdot(Q_O(s)-\tilde P)\,.
\end{equation*}
Suppose~$s$ is singular and~$Q_O(s)=Q_O(\tilde s)$. Then~$I=I_s=I_{\tilde s}=0$. Indeed, $\partial_s Q_O(s)=0$ and the other two equations express the envelope conditions at~$\tilde s$. This second image is finite, so~$\tilde b\ne0$.

We claim that~$D_O I\ne0$ at such a coincidence when~$O\notin\mathcal E$. Otherwise~$\dd w=-\tilde v(J\tilde u\cdot\dd O)/\tilde r$ gives
\begin{equation}\label{eq:comp}
 A^{\tr}w=\tilde\lambda J\tilde u\,.
\end{equation}
If~$k(s)>0$, substitute~\eqref{eq:comp} and~$W=\tilde r(\tilde u+\tilde\lambda\tilde v)$ into the left side of~\eqref{eq:cubic}. The result is
\begin{equation*}
 \tilde r\tilde\lambda^2\big(J\tilde u\cdot\tilde v+J\tilde v\cdot\tilde u\big)=0\,.
\end{equation*}
Hence~$\tilde v=\xi v$ for~$\xi\in\{-1,1\}$. Equations~\eqref{eq:A} and~\eqref{eq:comp} give~$\tilde\lambda J\tilde u=\xi\lambda Ju$, so~$\tilde u=\zeta u$ and~$\tilde\lambda=\xi\zeta\lambda$ for a sign~$\zeta$. Now~$W\ne0$, since~$u+\lambda v=0$ would require~$\lambda=1$ and normal incidence at a center. Comparing the two expressions for~$W$ yields~$r=\zeta\tilde r$, thus~$P=\tilde P$, a contradiction.

If~$k(s)=0$, then~$\lambda=-1$. The point~$Q$ is the reflection of~$O$ in the tangent at~$P$ and~$A$ is orthogonal. Let~$h_1,h_2$ be the distances of~$O,\tilde P$ from that tangent. Both points lie strictly on its inner side, so
\begin{equation*}
 |Q-\tilde P|^2-|O-\tilde P|^2=4h_1h_2>0\,.
\end{equation*}
This gives~$|\tilde\lambda|>1$, contradicting~\eqref{eq:comp} since~$|w|=1$.

On the three-dimensional manifold~$\{I=0,\ D_O I\ne0\}$, projection to the source has rank one at each coincidence just considered. Its tangent vectors satisfy~$D_O I[\dd O]=0$ there. Sard's theorem excludes all these sources at once. Together with the earlier exclusions and Lemma~\ref{lem:test}, this proves the almost-everywhere assertions.

To prove openness, suppose~$O_j\to O_0$ where the image of every flat has a unique preimage at~$O_0$, but there are collisions at~$O_j$ between flats~$s_j$ and parameters~$\tilde s_j\ne s_j$. By compactness and continuity of~\eqref{eq:q}, a subsequence of both parameters converges to the same flat. Use a common dual graph chart~\eqref{eq:chart}, translating~$x$ at each source so that~$s_j$ corresponds to zero. By smoothness we may choose the sign of~$f$ and shrink the chart so that~$\gamma$ has a uniform positive lower bound and~$|\gamma'|$ is uniformly bounded. The function~$H$ vanishes at zero. Taylor's formula and integration by parts give
\begin{equation}\label{eq:flat}
 \begin{aligned}
 f(x)-f(0)-xf'(0)
 &=\int_0^x(x-y)\gamma(y)H_y(y)\,\dd y\\
 &=\int_0^x\big(\gamma(y)-(x-y)\gamma'(y)\big)H(y)\,\dd y\,.
 \end{aligned}
\end{equation}
The factor in parentheses stays positive for small~$|x|$. The function~$H$ is nonnegative and positive somewhere in each open interval, since an arc with~$k=0$ would be a segment. The integral thus has the sign of~$x$ for~$x\ne0$. A collision with the tip at zero would make the left side zero by~\eqref{eq:chart}. This contradicts the choice of~$\tilde s_j$.
\end{proof}

We interpret cyclic order on a circle of period~$L_0$ by choosing real lifts~$s_1<\cdots<s_h<s_1+L_0$. In testing cyclic alternation we include the pair~$s_h,s_1+L_0$.

\begin{lemma}[Persistence]\label{lem:persist}
Suppose~$k>0$ everywhere and for some interior source the signs of~$H_s$ alternate strictly at~$2j$ cyclically ordered points, with~$j\ge1$. Then a nonempty open set of arbitrarily nearby sources has at least~$2j$ finite ordinary tips. With flats present, choose finitely many disjoint compact positive-curvature arcs and on each a finite ordered list of test points where~$H_s\ne0$. Each sign change between consecutive test points on the same arc contributes one finite ordinary tip on a common nonempty open set of arbitrarily nearby sources. All flat tips can be required simultaneously.
\end{lemma}

\begin{proof}
The signs persist on a neighborhood. Between successive opposite signs there is a zero. Choose a source in that neighborhood satisfying Theorem~\ref{th:generic}. Each chosen zero is simple and continues smoothly by the implicit function theorem. Finiteness persists. Near the zero some coordinate of the envelope has nonzero second derivative, uniformly on a smaller interval for nearby sources. Its strict extremum excludes another preimage there. The compact complementary parameter set stays away from the tip by continuity. Intersect these finitely many neighborhoods with the open set for all flats.
\end{proof}

\section{Ellipses and the second harmonic}\label{sec:polar}

Each ray from~$O$ meets~$C$ once and transversely. We may therefore use the polar angle~$\alpha\in\ang$ of~$P-O$ as parameter. Write~$e=e(\alpha)$, use primes for~$\alpha$ derivatives and set
\begin{equation*}
 h=h_O\colon\ang\to(0,\infty),\qquad h(\alpha)=1/r(s(\alpha)),\qquad
 P(\alpha)=P(s(\alpha))=O+e/h(\alpha)\,.
\end{equation*}
Put~$D_h=h^2+(h')^2$. Differentiating the parametrization gives~$P'=(-h'e+hJe)/h^2$. Taking the determinant with~$P''$ and dividing by~$|P'|^3$ gives
\begin{equation}\label{eq:polar}
 \sin\delta=\frac{h}{\sqrt{D_h}},\qquad
 k=\frac{h^3(h+h'')}{D_h^{3/2}},\qquad H=h+h''\,.
\end{equation}
The operator~$h\mapsto h'+h'''$ occurs in the four-vertex theorem for conics with a fixed focus~\cite[Theorem~3.3 in the preprint]{BJT}. Its connection with first caustics is discussed in~\cite[\S1, Catacaustics]{BT}. Lemma~\ref{lem:test} keeps track of the order of vanishing, including at flats.

\begin{prop}\label{prop:ellipse}
Let~$C$ be an ellipse and~$O$ an interior source. If~$O$ is a focus, $Q_O$ is constant. Otherwise~$Q_O$ has exactly four singular parameters, each an ordinary cusp as a parametrized germ. In particular, $N_C(O)\le4$ for all~$O$ and equality holds almost everywhere.
\end{prop}

\begin{proof}
Take the center as origin and write~$C=\{X:X^{\tr}M X=1\}$ with~$M$ a real symmetric positive definite~$2\times2$ matrix. Set~$c=1-O^{\tr}MO>0$, $B=cM+(MO)(MO)^{\tr}$ and~$q=e^{\tr}Be$. The positive root of the radial equation is
\begin{equation*}
 ch=O^{\tr}M e+\sqrt q,\qquad
 cH=\sqrt q+(\sqrt q)''=\frac{\det B}{q^{3/2}}\,.
\end{equation*}
Indeed, $q'=2(Je)^{\tr}Be$ and~$q''=2((Je)^{\tr}BJe-q)$, so the numerator is the determinant in the basis~$(e,Je)$. In principal axes of semilengths~$a_1\ge a_2>0$ write~$O=(O_1,O_2)$. Then
\begin{equation*}
 a_1^2a_2^2 B_{12}=O_1O_2,\qquad
 a_1^2a_2^2(B_{11}-B_{22})=a_2^2-a_1^2+O_1^2-O_2^2\,.
\end{equation*}
Thus~$B$ is scalar exactly at the foci~$(\pm\sqrt{a_1^2-a_2^2},0)$. There~$H$ is constant and~$Q_O$ has zero derivative everywhere. Otherwise~$q'$ is a nonzero second harmonic with four simple zeros. Apply Lemma~\ref{lem:test} and Theorem~\ref{th:generic}.
\end{proof}

\begin{example}[Two parameters at one point at infinity]\label{ex:ellipse}
For~$x^2/2+y^2=1$ take~$O=(0,0)$, distinct from the foci~$(\pm1,0)$. The four singular parameters give the axis endpoints. The parametrization~$(\sqrt2\cos t,\sin t)$, $t\in\ang$, has curvature~$\sqrt2/(1+\sin^2 t)^{3/2}$. At~$(0,\pm1)$ we have~$r=\sin\delta=1$ and~$k=1/2$. Both have~$b=0$ and map to~$[0:1:0]$. At~$(\pm\sqrt2,0)$, formula~\eqref{eq:q} gives~$(\pm2\sqrt2/3,0)$. Thus there are at most two finite cusp locations. This distinguishes a count of four ordinary parametrized germs from a count of four different points, even in the projective plane. In particular the projective count in~\cite[Corollary~1]{U} cannot be read as four distinct image points for every nonfocal source.
\end{example}

\paragraph{Choosing the source.}
The reciprocal radius~$h$ is the support function of the polar body
\begin{equation*}
 (K-O)^\circ=\{Y\in\R^2:Y\cdot(X-O)\le1\text{ for all }X\in K\}\,.
\end{equation*}
Indeed~$Y\cdot e\le1/r$, with equality for the outward normal at~$P$ divided by its dot product with~$P-O$. For positive curvature, $H=h+h''$ is the radius of curvature of this polar boundary, as follows by differentiating~$he+h'Je$. Green~\cite[Theorems~1--2]{Green} related vanishing of the second harmonic of a support function to six vertices under affine normalization. Here the only freedom is to move~$O$ before taking the polar.

\begin{lemma}\label{lem:fourier}
With~$i=\sqrt{-1}$, define the complex moment~$\mathcal M\colon\U\to\mathbb C$ by
\begin{equation*}
 \mathcal M(O)=\int_0^{2\pi}h_O(\alpha)\exp(2i\alpha)\,\dd\alpha\,.
\end{equation*}
There exists~$O_*\in\U$ with~$\mathcal M(O_*)=0$. If~$C$ is not an ellipse, $H_{O_*}'$ takes alternating strict signs at six cyclically ordered angles.
\end{lemma}

\begin{proof}
For~$X\in C$ let~$N=e(\nu)$, $\nu\in\ang$, be the outward unit normal there. One radius~$R>0$ works for interior tangent disks at every~$X$. Indeed in tangent coordinates the boundary is locally a graph with height at most~$B_0 x^2$ above its tangent for a common bound~$B_0>0$ on neighborhoods of a fixed size, by compactness and smoothness. A disk of sufficiently small radius~$R$ stays in this neighborhood and its lower arc has height at least~$x^2/(2R)$.

Put~$O=X-\eps N$ for~$0<\eps<R$, $c=e(\alpha)\cdot N$ and~$c_+=\max(c,0)$. Comparing radial lengths with the supporting half-plane and the disk gives
\begin{equation*}
 c_+\le\eps h_O(\alpha)\le
 \frac{(R-\eps)c+\sqrt{(R-\eps)^2c^2+2R\eps-\eps^2}}{2R-\eps}\,.
\end{equation*}
The upper bound is the rationalized reciprocal exit distance in the disk, multiplied by~$\eps$. It converges uniformly to~$c_+$ on~$[-1,1]$. Since~$\int_{-\pi/2}^{\pi/2}\cos t\exp(2it)\,\dd t=2/3$, we obtain uniformly in~$X$ as~$\eps\downarrow0$
\begin{equation*}
 \eps\mathcal M(X-\eps N)=\tfrac23\exp(2i\nu)+o(1)\,.
\end{equation*}
The normal turns once, since strict support makes the normal map a bijection and~$k\ge0$. The moment loop thus winds twice about zero. The source loop contracts inside the convex interior and~$\mathcal M$ is continuous there. If it never vanished this would contract a loop of winding number two in the punctured plane.

At a zero~$O_*$, $g=H_{O_*}'$ is orthogonal to all trigonometric polynomials of degree at most two. Indeed,
\begin{equation*}
 \int_0^{2\pi}g(\alpha)\exp(ij\alpha)\,\dd\alpha=0\qquad (j=0,1,2)\,.
\end{equation*} Differentiation kills constants, $1+\partial_\alpha^2$ kills first harmonics, and the moment removes the second. If~$g=0$ identically, then~$h=A+B\cdot e$ for~$A\in\R$ and~$B\in\R^2$ with~$A>|B|$. Writing~$Y=P-O_*$ gives~$A|Y|=1-B\cdot Y$. Squaring gives an ellipse since~$A^2\operatorname{Id}-BB^{\tr}$ is positive definite. No extraneous branch is possible since~$|B|<A$.

Otherwise, in the absence of six alternating signs there are at most four cyclic transitions between positive and negative values. Indeed, group the nonzero values into successive runs of the same sign, ignoring intervening zeros. Six runs would give six test points. Write the number of transitions as~$2j$ with~$j\in\{0,1,2\}$. If~$j>0$, choose one zero at each transition, anywhere on a separating zero interval, with real lifts~$\alpha_1<\cdots<\alpha_{2j}<\alpha_1+2\pi$. The product
\begin{equation*}
 \prod_{i=1}^{2j}\sin\big((\alpha-\alpha_i)/2\big)
\end{equation*}
is~$2\pi$-periodic because the number of factors is even. It is a trigonometric polynomial of degree at most~$j$, with empty product one. Up to sign it agrees in sign with~$g$ wherever~$g\ne0$, contradicting orthogonality.
\end{proof}

When~$m=0$ and~$C$ is not an ellipse, Lemma~\ref{lem:persist} now gives six finite ordinary tips. At a flat, however, a sign change may remain at a multiple zero under every source perturbation. This is why we next count extrema inside positive arcs.

\section{Counting on arcs of positive curvature}\label{sec:flats}

Assume~$Z\ne\varnothing$. We identify~$s$ with~$X=P(s)$, so~$k(X)=k(s)$, $T(X)=T(s)$, $H_O(X)=H_O(s)$ and we also write~$Z$ for~$P(Z)$. On each component of~$S\setminus Z=\{s:k(s)>0\}$ we use increasing arclength on a real lift. Even when the endpoints represent the same flat we treat them as opposite ends of the interval. The function~$H$ is positive there with zero endpoint values. A \emph{valley} is a closed subinterval~$[a,b]$ of such a component with an interior point~$x$ satisfying
\begin{equation}\label{eq:valley}
 H(x)<\min\{H(a),H(b)\}\,.
\end{equation}

\begin{lemma}\label{lem:count}
Suppose that for one interior source there are~$j$ pairwise disjoint valleys distributed among~$l$ distinct positive components, where components with no chosen valley are allowed. For integers~$j\ge0$ and~$l\ge1$, an open set of arbitrarily nearby sources has at least~$l+2j$ finite ordinary tips from positive curvature, together with all the flat tips.
\end{lemma}

\begin{proof}
On a component with~$i$ valleys, the mean value theorem gives a positive derivative somewhere before the first valley, a negative and then a positive derivative within each valley, and a negative derivative after the last. With no valley, use any interior positive value between the zero endpoints. There are~$2i+1$ transitions on a compact subarc. Sum and apply Lemma~\ref{lem:persist}.
\end{proof}

For finite~$m>0$ there are~$m$ components. If~$Z$ is infinite there are infinitely many, since a dense union of finitely many open arcs leaves only finitely many endpoints. Each component contains a maximum. Theorem~\ref{th:generic} therefore gives infinitely many ordinary tips almost everywhere, and Lemma~\ref{lem:count} gives the open sets for any prescribed finite count.

In this section and the next, $p$ denotes a boundary source. For~$p\in C$ and~$X\in C\setminus\{p\}$ use the same angle convention as in~\eqref{eq:H}, with
\begin{equation*}
 r_p(X)=|X-p|,\qquad u_p(X)=\frac{X-p}{r_p(X)},\qquad
 H_p(X)=\frac{k(X)}{(u_p(X)\cdot(-JT(X)))^3}\,.
\end{equation*}
Every chord between distinct boundary points is transverse at its ends by strict support. Hence the denominator is positive and the data vary smoothly away from coincidence.

\begin{lemma}\label{lem:near}
Let~$p\in C$ have~$k(p)>0$. For all sufficiently small~$\eps>0$, the interior source~$O_\eps=p+\eps JT(p)$ gives a valley on an arc shrinking to~$p$. Any fixed finite collection of strict tests~\eqref{eq:valley} for~$H_p$ on intervals away from~$p$ persists.
\end{lemma}

\begin{proof}
Take arclength zero at~$p$. We write~$\mathcal O(g)$ for a term bounded in norm by a constant times~$|g|$ in the limit under consideration. Taylor expansion gives
\begin{equation*}
 P(s)-O_\eps=sT(0)+\big(\tfrac12 k(0)s^2-\eps\big)JT(0)+\mathcal O(s^3)\,.
\end{equation*}
At~$s=\pm\sqrt\eps$ the length is comparable to~$\sqrt\eps$ and the normal component relative to~$T(s)=T(0)+\mathcal O(s)$ is~$\mathcal O(\eps)$. Thus~$\sin\delta=\mathcal O(\sqrt\eps)$ there. Both values of~$H_{O_\eps}$ tend to infinity while~$H_{O_\eps}(p)=k(p)$. The remaining assertions follow from transversality and continuity.
\end{proof}

For finite~$m\ge3$ one valley suffices. Apply Lemma~\ref{lem:near} at any positive point, then use all~$m$ components in Lemma~\ref{lem:count}. This gives~$m+2$ tips from positive curvature.

\paragraph{One flat.}
Let~$F$ be the only flat. The boundary-source function~$H_F$ is unbounded on both sides of~$F$. On a short one-sided arc of length~$a$ starting at~$F$, choose~$X$ of maximum curvature. The chord direction lies between the extremal tangent directions along the arc, up to reversing orientation, since the chord is an integral of unit tangents in a sector of angle less than~$\pi$. Its incidence sine at~$X$ is bounded by the total turning, which is at most~$a k(X)$, so
\begin{equation*}
 H_F(X)\ge\frac{1}{a^3 k(X)^2}\longrightarrow\infty\qquad(a\downarrow0)\,.
\end{equation*}
Choose~$A,M,B$ in this order along~$C\setminus\{F\}$, with~$H_F(M)$ smaller than both endpoint values. Move the boundary source slightly from~$F$ to a positive point~$p$ before~$A$, preserving the inequalities. Lemma~\ref{lem:near} gives a second valley disjoint from~$[A,B]$. Applying Lemma~\ref{lem:count} with~$l=1$ and~$j=2$ gives five ordinary tips from positive curvature.

With two flats the same boundary-source argument puts the two large values on different components. To force an additional valley on a positive-curvature arc we will first construct a point of high contact with an ellipse inside the mirror.

\section{An inscribed ellipse and the two-flat case}\label{sec:two}

For an integer~$j\ge1$, two smooth curves have contact of multiplicity at least~$j$ at a common point if, in coordinates centered there with a common transverse vertical direction, their graphs~$y=f_1(x)$ and~$y=f_2(x)$ satisfy
\begin{equation*}
 f_1^{(i)}(0)=f_2^{(i)}(0)\qquad(0\le i<j)\,.
\end{equation*}
This allows infinite contact. Let~$D$ be the closed region enclosed by an ellipse. We call the ellipse \emph{inscribed} if~$D\subseteq K$ and~$\partial D\cap C\ne\varnothing$.

\begin{prop}\label{prop:contact}
If~$C$ has exactly two flats, there is an inscribed ellipse with contact of multiplicity at least six at a point~$X$ of positive curvature.
\end{prop}

Thorbergsson and Umehara~\cite[Propositions 3.11--3.12]{TU} shorten intervals between conic contacts. Their Theorem~4.1 concerns curves without flats. Their Proposition~5.1 and Remark~(i) also treat arcs with flat endpoints, without a finite-order assumption. For the focal argument below it matters that the ellipse lies in the original body~$K$. We maintain that inclusion at every step by comparing quadratic polynomials on the entire real line.

\begin{proof}
\emph{Tangent coordinates.}
At an anchor~$A\in C$ use coordinates~$X=A+xT(A)+yJT(A)$, so~$K$ lies in~$y\ge0$. For this proof introduce scalar projective coordinates
\begin{equation*}
 u=x/y,\qquad v=1/y\qquad(y>0)\,.
\end{equation*}
The remaining boundary is the graph~$v=f_A(u)$ of a smooth function~$f_A\colon\R\to(0,\infty)$. Primes in this proof denote derivatives in the displayed variable. Indeed the ray~$t(u,1)$, $t>0$, exits transversely at~$t=1/f_A(u)$. The image of the body in the chart is the epigraph. Projective transformations preserve segments in this chart, so~$f_A$ is convex with no affine interval. As contact with tangent lines is preserved, $f_A''$ vanishes precisely at the remaining flats.

Suppress the subscript~$A$. A quadratic~$P_0(u)=l_0 u^2+m_0u+n_0$ with~$l_0>0$ and~$P_0\ge f$ represents the inscribed ellipse
\begin{equation}\label{eq:conic}
 l_0 x^2+m_0xy+n_0 y^2=y\,.
\end{equation}
Its quadratic form is positive definite since~$P_0>0$ everywhere. Its filled interior in the chart is~$v\ge P_0(u)$, and the only remaining point is~$A$. Conversely any inscribed ellipse through~$A$ takes this form by tangency. Finite contacts have the multiplicities of the corresponding zeros of~$P_0-f$.

To describe infinity in this chart, write the boundary near~$A$ as~$y=x^2\phi(x)$. Then
\begin{equation}\label{eq:anchor}
 f(u)/u^2=\phi(x),\qquad 1/u=x\phi(x),\qquad \phi(0)=k(A)/2\,.
\end{equation}
Large~$|u|$ corresponds to approaching~$A$ because the tangent meets~$K$ only there. At a flat anchor, $f(u)=o(u^2)$. At a positive anchor let~$l_A=\phi(0)>0$. The local inverse of~$z=x\phi(x)$ satisfies~$x(z)=z/l_A+\mathcal O(z^2)$. With~$n_A=\tfrac12(\phi\circ x)''(0)$, Taylor expansion gives
\begin{equation}\label{eq:exp}
 f(u)=l_A u^2+\frac{\phi'(0)}{l_A}u+n_A+\mathcal O(1/|u|)\,.
\end{equation}
The remainder is smooth in~$1/u$ and vanishes there at zero. Its second derivative in~$u$ tends to zero. The expansion is locally uniform in positive anchors by the implicit function theorem with parameters. The branch of~\eqref{eq:conic} at zero has expansion~$y=l_0x^2+m_0 l_0 x^3+\mathcal O(x^4)$. Thus contact of multiplicity at least four forces~$l_0=l_A$ and~$m_0=\phi'(0)/l_A$. In particular~$f-P_0$ is bounded and~$(f-P_0)''\to0$ at both ends.

\emph{Two initial contacts.}
Call the flats~$a,b$ and anchor at~$a$. Let~$u_b$ represent~$b$. The function
\begin{equation*}
 \frac{f(u)-f(u_b)-f'(u_b)(u-u_b)}{(u-u_b)^2}
\end{equation*}
is strictly positive for~$u\ne u_b$. It tends to zero at~$u_b$ because~$f''(u_b)=0$ and at both infinities by~\eqref{eq:anchor}. Its positive maximum~$M$ occurs at a finite~$u_c\ne u_b$. Adding~$M(u-u_b)^2$ to the tangent polynomial at~$u_b$ gives a majorant~$P_0$ touching at both~$u_b$ and~$u_c$.

\emph{Shortening a contact interval.}
Write~$g=f-P_0\le0$. Let~$I$ be either a finite closed interval with zero values at both ends, or a closed half-line with a zero at the finite end, $g$ bounded and~$g''\to0$ at infinity. If~$g$ vanishes on~$I$, any interior point of the coincident arc suffices. Otherwise~$g''$ attains a positive maximum at an interior point~$d_0$. Indeed concavity would force equality on a finite interval or unbounded descent on a half-line. At finite endpoints~$g''\le0$ by global maximality of the value zero.

Let~$R$ be the quadratic Taylor polynomial of~$g$ at~$d_0$. Since~$R''\ge g''$ on~$I$, matching value and slope gives~$R\ge g$ there. Also~$R(d_0)<0$, as a zero of~$g$ cannot have positive second derivative. At each finite endpoint~$R\ge0$. The negative set of this strictly convex quadratic is an interval containing~$d_0$, so~$R\ge0$ off~$I$. Hence~$P_0+R$ majorizes~$f$ everywhere. Since~$g'''(d_0)=0$, the new contact has multiplicity at least four. Its curvature is positive because~$f''(d_0)=2l_0+g''(d_0)>0$.

Apply this step first between~$u_b,u_c$ to obtain a point~$D$ with fourfold or higher contact and an ellipse also tangent at~$a$. Of the two arcs from~$D$ to~$a$, one avoids~$b$. Anchor at~$D$. This arc corresponds to a half-line, with the estimates just proved in~\eqref{eq:exp}. The same step gives a contact~$D'$ strictly inside that arc for a new ellipse also tangent at~$D$. We have obtained a compact arc~$I_0$ between~$D,D'$ free of flats.

\emph{Passing to the shortest length.}
Consider subarcs of~$I_0$ with distinct endpoints~$S_1,S_2$ admitting an inscribed ellipse with contact multiplicities at least four and two, respectively. Allow either order on the arc. Choose a sequence with lengths tending to the infimum and pass to convergent endpoints~$S_{1,j}\to S_1$, $S_{2,j}\to S_2$. For~$j=1,2,\ldots$ write~$P_j(u)=l_j u^2+m_j u+n_j$ for the majorant in coordinates anchored at~$S_{1,j}$. By~\eqref{eq:exp} the first two coefficients vary smoothly with this anchor. If~$u_j$ represents~$S_{2,j}$, the remaining coefficient is
\begin{equation*}
 n_j=f_{S_{1,j}}(u_j)-l_j u_j^2-m_j u_j\,.
\end{equation*}
When~$S_1\ne S_2$ this has a finite limit by transversality. Otherwise~$|u_j|\to\infty$ and~\eqref{eq:exp} is uniform since the curvature on~$I_0$ is bounded below by a positive constant. Thus~$n_j$ again converges. For each finite~$u$ the majorant inequality passes to the limit. The leading coefficient stays positive, so the limit still defines an inscribed ellipse.

For distinct limiting endpoints the contacts persist by smooth convergence, and the half-line step shortens the limiting arc, contradicting minimality unless we already have coincidence on an arc. For coincident endpoints restrict the equations~\eqref{eq:conic}, with the right side subtracted, to a common arclength chart. The resulting smooth functions converge with all derivatives. Zeros of multiplicities at least four and two coalesce. Repeated Rolle's theorem gives zeros of each derivative through order five in the shrinking intervals, counting the surviving endpoint zeros at each step. Thus the limit vanishes through order five. Since the ellipse is regular, this gives the claimed graph contact.
\end{proof}

\begin{lemma}\label{lem:focus}
Suppose an inscribed ellipse has contact of multiplicity at least five at~$X\in C$ with~$k(X)>0$. There is a boundary source~$p\ne X$ for which~$H_p$ has a nondegenerate local minimum at~$X$.
\end{lemma}

\begin{proof}
The two focal sources make~$H$ stationary to second order at~$X$. We move the source to the boundary while keeping~$X$ critical and making the second derivative positive.

On a positive arc put
\begin{equation*}
 q=\frac{k_s}{3k},\qquad B=q^2-q_s,\qquad c=\cot\delta,\qquad
 e_0=\frac{\sin\delta}{r}-k,\qquad E=\tfrac13(\log H)_s\,.
\end{equation*}
At fixed source we have~$\delta_s=-e_0$, $c_s=(1+c^2)e_0$ and
\begin{equation*}
 (e_0)_s=-c(k+e_0)(k+2e_0)-k_s\,.
\end{equation*}
Therefore~$E=q+ce_0$. Substituting~$q=-ce_0$ and~$k_s=3kq$ into its derivative yields
\begin{equation}\label{eq:station}
 E_s\big|_{E=0}=e_0^2-B-k^2c^2\,.
\end{equation}

At either focus, Proposition~\ref{prop:ellipse} and its calculation give constant~$H$ on the ellipse. The tangent, curvature and first two arclength derivatives of curvature agree at~$X$ by equality of graph derivatives through order four. Hence~$E=E_s=0$ there for~$C$ at either focus. Label the foci~$F_i\in\U$ and put~$r_i=|X-F_i|$, $u_i=(X-F_i)/r_i$ for~$i=1,2$. For a circle use its center twice. Differentiating the constant sum of distances along the ellipse shows that the incident unit vectors have opposite tangential components. Thus~$a_0=u_1\cdot(-JT)=u_2\cdot(-JT)>0$. The second derivative of each distance is~$a_0^2/r_i-ka_0$, giving
\begin{equation*}
 2k=a_0(1/r_1+1/r_2)\,.
\end{equation*}
Choose a focus at distance~$r_*=\max(r_1,r_2)$ and denote the corresponding values of~$e_0,c$ by~$e_*,c_*$. Then~$e_*=a_0/r_*-k\le0$.

Freeze the data of~$C$ at~$X$. For~$e_0>-k$ and~$c\in\R$ the corresponding source is
\begin{equation*}
 O(e_0,c)=X+\frac{-cT+JT}{(k+e_0)(1+c^2)}\,.
\end{equation*}
If~$e_*<0$, start at the farther focus and decrease~$e_0$ toward~$-k$, with~$c=-q/e_0$. This keeps~$E=0$. By~\eqref{eq:station},
\begin{equation*}
 E_s=e_0^2-B-k^2q^2/e_0^2>0\qquad(-k<e_0<e_*)\,,
\end{equation*}
since the expression vanishes at~$e_*$ and is strictly increasing in~$e_0^2$. The cotangent remains bounded and the distance from~$X$ tends to infinity. The first boundary crossing gives~$p\ne X$ with~$(H_p)_{ss}=3H_p E_s>0$.

If~$e_*=0$, then~$q=0$ and~$B=-k^2c_*^2$. Take the other intersection~$p$ of the inward normal at~$X$ with~$C$. There~$c=0$ for the chord to~$X$, so~$E=0$ and~$E_s=e_0^2+k^2c_*^2$. If~$c_*=0$ too, the focus is at normal distance~$1/k$ and is interior. Hence~$|X-p|>1/k$, giving~$e_0\ne0$. In either case~$E_s>0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:count}]
For two flats, Proposition~\ref{prop:contact} and Lemma~\ref{lem:focus} give a strict valley about~$X$ for~$H_p$, disjoint from~$p$. If~$p$ is flat, move the source slightly along~$C$ to a positive point while retaining the strict inequalities. Lemma~\ref{lem:near} then produces a second disjoint valley. Lemma~\ref{lem:count} gives~$2+2\cdot2=6$ ordinary tips from positive curvature, whether the valleys belong to the same component or different ones.

This completes the positive-curvature counts of~\eqref{eq:bound} together with Sections~\ref{sec:polar} and~\ref{sec:flats}. In each finite case with flats, choose the final inward displacement smaller than~$\eta$ and keep the perturbation inside the stated distance bound. All flats give additional finite tips by Lemma~\ref{lem:persist}. Exactly~$d$ of them are ordinary by Lemma~\ref{lem:test}.
\end{proof}

\section{Sharp counts near a circle}\label{sec:sharp}

We prove Theorem~\ref{th:sharp}. A displacement of the source by distance~$a$ changes the leading term of the cusp equation for a circle at order~$a^2$. The deformation of the mirror enters at order~$\eps$. Both terms must therefore be kept when~$a$ is of order~$\sqrt\eps$. A separate limit is needed for sources approaching the boundary.

\paragraph{An equation regular up to the limiting circle.}
Fix the integer~$n\ge3$ of Theorem~\ref{th:sharp} and return to the support function~$p(\theta)=1+\eps\cos(n\theta)$. We use the outward normal angle~$\theta\in\ang$ and primes denote~$\dd/\dd\theta$. Put~$N=e(\theta)$, $T=JN$ and
\begin{equation*}
 P=pN+p'T,\qquad \rho=p+p''=1-(n^2-1)\eps\cos(n\theta)\,.
\end{equation*}
For~$0<\eps<1/(n^2-1)$ we have~$P'=\rho T$ with~$\dd s/\dd\theta=\rho>0$. In every direction~$e(\eta)$ the derivative of~$P\cdot e(\eta)$ is~$\rho\sin(\eta-\theta)$, giving a unique maximum at~$\theta=\eta$. Thus every supporting face of the convex hull is a single point of this curve, which parametrizes the boundary injectively with curvature~$1/\rho$. The support function is~$p$, so the open disk of radius~$1-\eps$ lies inside. Rotation through~$2\pi/n$ preserves this body. A noncircular ellipse would have to preserve its unique major axis under this rotation, and a circle would have to be centered at the origin with constant support.

For~$O\in\U_\eps$ write~$O=a e(\psi)$ with~$a=|O|$ and~$\psi\in\ang$, choosing any~$\psi$ when~$a=0$. Set~$x=\theta-\psi$ and resolve the chord into its normal and tangent components
\begin{equation*}
 w=p-a\cos x>0,\qquad z=p'+a\sin x,\qquad r^2=w^2+z^2\,.
\end{equation*}
Then~$w'=z$, $z'=\rho-w$, $rr'=\rho z$ and~$H=r^3/(\rho w^3)$. Multiplying~$H'$ by the positive factor~$wr^2/(3H)$ preserves its zeros and signs and gives
\begin{equation}\label{eq:L}
 F(\eps,a,\psi,\theta)=\frac{wr^2}{3}(\log H)'
 =z(\rho w-r^2)-\frac{\rho'}{3\rho}wr^2\,.
\end{equation}
Using~$r^2=w^2+z^2$, the right side defines a smooth real function for~$|\eps|<1/(n^2-1)$, $a\ge0$ and~$(\psi,\theta)\in\ang^2$, even if the source leaves the body or the chord vanishes. We compare it with~$H'$ only for interior sources. At~$\eps=0$ we get
\begin{equation}\label{eq:first}
 F(0,a,\psi,\theta)=a^2\sin x(\cos x-a),\qquad
 \partial_\eps F(0,0,\psi,\theta)=-D_n\sin(n\theta)\,.
\end{equation}
For the second equality, at~$a=0$ both~$z$ and~$\rho w-r^2$ are of order~$\eps$, while~$\rho'=3\eps D_n\sin(n\theta)$.

\paragraph{Counting zeros under limits.}
For an integer~$j\ge1$, convergence~$f_i\to f$ in~$C^j(\ang)$ means
\begin{equation*}
 \max_{0\le q\le j}\ \sup_{\theta\in\ang}|\partial_\theta^q(f_i-f)(\theta)|\longrightarrow0\,.
\end{equation*}
If functions converge in~$C^j$ to a function with a zero of order~$j$, the approximants have at most~$j$ distinct zeros on a sufficiently short closed arc around it. The limiting~$j$th derivative stays away from zero there, so Rolle's theorem applies repeatedly. For finitely many zeros take disjoint such arcs. Uniform convergence excludes zeros on the remaining compact set. We will also use the fact that a nonzero trigonometric polynomial of degree at most~$n$ has at most~$2n$ zeros counted with multiplicity, since multiplication by~$\exp(in\theta)$ gives a polynomial of degree at most~$2n$ in~$\exp(i\theta)$.

Suppose there are sources with more than~$2n$ distinct zeros along a sequence~$\eps\downarrow0$. Since~$a<1+\eps$, take a subsequence with~$a\to a_0\in[0,1]$ and~$\psi\to\psi_0$. All angular limits below hold with every fixed number of derivatives by smoothness of the right side of~\eqref{eq:L}. If~$a_0>0$, formula~\eqref{eq:first} gives a limiting function with four zeros counted with multiplicity. At~$a_0=1$ these are a triple zero at~$\theta=\psi_0$ and a simple one at~$\psi_0+\pi$.

If~$a_0=0$, pass to a further subsequence with~$a^2/(a^2+\eps)\to\tau\in[0,1]$. The identity
\begin{equation*}
 F(\eps,a,\psi,\theta)-F(0,a,\psi,\theta)
 =\eps\int_0^1\partial_\eps F(t\eps,a,\psi,\theta)\,\dd t
\end{equation*}
gives
\begin{equation*}
 \frac{F}{a^2+\eps}\longrightarrow
 \frac{\tau}{2}\sin(2\theta-2\psi_0)-(1-\tau)D_n\sin(n\theta)\,.
\end{equation*}
The frequencies differ, so this polynomial is nonzero for every~$\tau$. In both cases the zero count contradicts the supposition. Thus for all sufficiently small~$\eps$ there are at most~$2n$ singular parameters for every interior source.

\paragraph{The central disk.}
Set~$A=a^2/\eps$. For bounded~$A$, Taylor expansion using~\eqref{eq:first} gives, uniformly in~$\psi$,
\begin{equation}\label{eq:G}
 \frac{F}{\eps}=G_{A,\psi}(\theta)+\mathcal O(\sqrt\eps),\qquad
 G_{A,\psi}(\theta)=\frac{A}{2}\sin(2\theta-2\psi)-D_n\sin(n\theta)\,.
\end{equation}
The error in each fixed angular derivative is~$\mathcal O(a^3/\eps+a+\eps)$, with constant depending on~$n$, the derivative order and the bound on~$A$. Fix~$0<A_-<2D_n$. For~$A\le A_-$ the signs at the successive extrema of~$\sin(n\theta)$ alternate since~$D_n-A_-/2>0$. There are exactly~$2n$ singular parameters by the upper bound. Theorem~\ref{th:generic} gives~$2n$ finite ordinary tips almost everywhere in this disk, and Lemma~\ref{lem:persist} gives an open set attaining the maximum. In fact every finite lower bound on~$N_\eps$ is an open condition by the same persistence proof. We have
\begin{equation*}
 R_{\rm in}(\eps)\ge\sqrt{A_-\eps}
\end{equation*}
for all small~$\eps$.

For the reverse estimate put~$\theta_*=\pi/(2n)$, $\psi_*=\theta_*-\pi/4$ and~$t=\theta-\theta_*$. Then
\begin{equation*}
 G_{A,\psi_*}(\theta)=\tfrac A2\cos(2t)-D_n\cos(nt)\,.
\end{equation*}
At~$A=2D_n$ the point~$t=0$ is a double zero with second derivative~$D_n(n^2-4)>0$. Choose a small closed arc about zero on which~$\cos(2t)>0$ and the limiting function is positive except at zero. On the complement the zeros have total multiplicity at most~$2n-2$. The Rolle argument preserves this upper bound there for every sufficiently small~$C^{2n}$ perturbation, since the endpoints are nonzeros. Fix~$A>2D_n$ sufficiently close to~$2D_n$. The function is now strictly positive on the chosen arc and still satisfies the complementary bound. By~\eqref{eq:G} both properties hold for~$F/\eps$ on a neighborhood of~$O=\sqrt{A\eps}\,e(\psi_*)$ for all sufficiently small~$\eps$. This neighborhood meets the open disk of radius~$\sqrt{A\eps}$ in a set of positive area. Hence~$R_{\rm in}(\eps)\le\sqrt{A\eps}$. Letting~$A_-\uparrow2D_n$ and~$A\downarrow2D_n$ proves the first limit.

\paragraph{The outer radius.}
Fix~$A_+>nD_n$. Suppose that along a sequence~$\eps\downarrow0$ there are sources with~$a^2\ge A_+\eps$ and more than four singular parameters. As above a positive limiting radius is impossible. For~$a\to0$ take a subsequence with~$\psi\to\psi_0$ and~$D_n\eps/a^2\to d_0\le D_n/A_+<1/n$. From~\eqref{eq:first} and the integral remainder,
\begin{equation*}
 F/a^2\longrightarrow \tfrac12\sin(2\theta-2\psi_0)-d_0\sin(n\theta)\,.
\end{equation*}
Replacing~$d_0$ by any~$\xi\in[0,d_0]$ cannot give a multiple zero. The function and derivative equations there would imply
\begin{equation*}
 1=4\xi^2\sin^2(n\theta)+n^2\xi^2\cos^2(n\theta)\le n^2d_0^2<1\,.
\end{equation*}
By compactness and the implicit function theorem the number of zeros is constant along this interval. It is four at zero. This contradicts the assumed count by the Rolle argument, so~$R_{\rm out}(\eps)\le\sqrt{A_+\eps}$ for small~$\eps$.

Finally choose~$2D_n<A<nD_n$ and~$\psi=0$. At the angles~$-\pi/4,\pi/4,3\pi/4,5\pi/4$ the signs of~$G_{A,0}$ are respectively~$-,+,-,+$. Since~$G_{A,0}(0)=0$ and~$G'_{A,0}(0)=A-nD_n<0$, two more angles just before and after zero give signs~$+,-$. These six alternating signs persist by~\eqref{eq:G} in an open neighborhood of~$\sqrt{A\eps}\,e(0)$. Its intersection with~$\{|O|>\sqrt{A\eps}\}$ is open and nonempty, so Theorem~\ref{th:generic} supplies sources there with at least six ordinary tips. Thus~$R_{\rm out}(\eps)\ge\sqrt{A\eps}$. Taking~$A\uparrow nD_n$ and~$A_+\downarrow nD_n$ proves the second limit in~\eqref{eq:limits} and completes the proof of Theorem~\ref{th:sharp}.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\end{document}